\documentclass[11pt]{article}
\usepackage[letterpaper,margin=1in,headheight=15pt,headsep=19pt,footskip=30pt]{geometry}
\usepackage{amsmath,amssymb,booktabs,array,tabularx,microtype,fancyhdr,xcolor,tikz}
\usepackage{amsthm}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usetikzlibrary{arrows.meta,calc}
\definecolor{ink}{HTML}{122F41}
\definecolor{sea}{HTML}{006B63}
\definecolor{rust}{HTML}{A1421B}
\definecolor{slate}{HTML}{465D6C}
\definecolor{line}{HTML}{BBCFD0}
\definecolor{wash}{HTML}{E2F1EC}
\usepackage[unicode,colorlinks,linkcolor=sea,citecolor=sea,urlcolor=sea,bookmarksopen=true,
 bookmarksopenlevel=2,bookmarksnumbered=true]{hyperref}
\usepackage{bookmark}
\newcommand{\runningtitle}{Tensor Geometry of Shared Signals}
\bookmarksetup{open,openlevel=1,numbered}
\renewcommand{\sectionmark}[1]{\markboth{Section~\thesection}{}}
\renewcommand{\headrulewidth}{.35pt}
\fancypagestyle{opening}{\fancyhead{}\fancyfoot[L]{}\renewcommand{\headrulewidth}{0pt}}
\newtheoremstyle{series}{6pt}{6pt}{\normalfont}{}{\bfseries\color{sea}}{.}{.5em}{\thmname{#1}\thmnumber{ #2}\thmnote{.\enspace\color{ink}#3}}
\theoremstyle{series}
\newtheorem{theorem}{Theorem}
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\Cov}{\operatorname{Cov}}
\newcommand{\sephead}[1]{\clearpage\section[#1]{\color{ink}#1}}
\newcommand{\key}[1]{\textcolor{sea}{\textbf{#1}}}
\hypersetup{pdfauthor={Zhongpai Gao},
pdftitle={Tensor Geometry of Shared Signals: Spectral Identification and Minimax Sample Complexity},
pdfsubject={Counting exact and approximate shared linear signals from covariances or paired observations}}
\begin{document}
\fancypagestyle{seriesfirst}{\fancyhf{}
\fancyhead[L]{\footnotesize\sffamily\bfseries\color{sea}T8\quad / \quad SHARED SIGNALS}
\fancyhead[R]{\footnotesize\sffamily\bfseries\color{sea}8 OF 8}
\fancyfoot[R]{\small\sffamily\bfseries\color{ink}\thepage}
\renewcommand{\headrulewidth}{.35pt}}
\thispagestyle{seriesfirst}
\pdfbookmark[0]{Tensor Geometry of Shared Signals}{cover}
{\fontsize{22}{26}\selectfont\bfseries\color{ink}Tensor Geometry of Shared Signals:\par}
{\fontsize{14.6}{19}\selectfont\bfseries\color{ink}Spectral Identification and Minimax Sample Complexity\par}
\medskip
\noindent{\large\color{ink}Zhongpai Gao\hfill\small\sffamily\href{https://gaozhongpai.github.io/TensorGeometry/}{gaozhongpai.github.io/TensorGeometry/}\par}
\medskip
\textbf{Abstract.}
Two encoders see the same input. How many independent signals can
a linear decoder recover from either view? We count the canonical
correlations at or above a prescribed threshold.
For exact sharing, with smaller marginal rank $m$, the worst case
requires $m$ fixed smooth covariance queries but only
$\lceil\log_2(m+1)\rceil$ adaptive queries. With paired observations
we instead give matching sample bounds under a joint leverage cap.
For approximate sharing the distance to the threshold matters even
when both marginal laws are known. At the smallest scalar cap,
the geometry of the support can save a power of this distance.
We illustrate the distinction on two digit classifiers.

\section{Results and assumptions}
Two encoders return $X=(A,B)$ and $Y=(A,C)$ on each example, where $A,B,C$ are independent fair signs. Each output has two features.
Only multiples of $A$ can be read linearly from both, so the shared dimension is one. What if each encoder rotates its coordinates?
\par For square-integrable paired features $X,Y$, center and whiten each on its covariance support so $\E XX^\top=I_p$, $\E
YY^\top=I_q$. Population queries assume known ranks and whitening maps. Set $m=\min(p,q)\ge1$. In the space of centered
square-integrable variables, put
\[
 U=\{a^\top X:a\in\R^p\},\quad V=\{b^\top Y:b\in\R^q\},\quad
 d=\dim(U\cap V).
\]
Equality means almost sure equality on paired examples. A change of
basis leaves $d$ unchanged. Semantic equivalence is a different question.

\begin{center}
\begin{tabular}{@{}lcc@{}}
\toprule
Target & Fixed queries & Sequential queries\\
\midrule
$d$ or minimum lossless width & $m$ & $\lceil\log_2(m+1)\rceil$\\
Whole linear error curve & $m$ & $m$\\
$d$ with a known spectral gap & $1$ & $1$\\
\bottomrule
\end{tabular}
\end{center}
\textbf{Measurement model.} One query returns the exact real covariance
of two scalar functions, one per model, applied to finitely many
independent paired examples. Different functions on the two sides are
allowed. Functions may be chosen using previous replies. For each
fixed history, the reply must be $C^1$ in the Gaussian family on
page~\pageref{flag}, extending to an open neighborhood of the corner.
Polynomial probes meet this condition. The decoder can be discontinuous.
We study deterministic protocols with worst-case guarantees. The table
counts neither samples nor operations. If the full covariance matrices
are available, ordinary linear algebra suffices.

\key{Reading guide.} Pages 2--9 cover queries, the cost of sharing and symmetries.
Pages~\pageref{sample}--\pageref{orbit} switch to paired samples with unknown
whitening. On page~\pageref{digits} two trained networks share four
directions at $10\%$ prediction error and none at zero error.
Theorem~\ref{gaprate} on page~\pageref{samplegap} gives matching sample bounds
for counting near matches. Theorem~\ref{transition} explains why, for a
single pair of signals, enforcing the leverage bound can save a power
of the gap over simply thresholding the sample correlation.

\sephead{When can one covariance equal the dimension?}
Write $P_U,P_V$ for orthogonal projections and $C=\E XY^\top$.
Let $\sigma_i$ be its singular values and $\lambda_i=\sigma_i^2$,
including zeros through $m$. The coordinate isometries $J_X a=a^\top X$
and $J_Y b=b^\top Y$ give $C=J_X^*J_Y$.
The compression $J_X^*P_VJ_X=CC^\top$ has eigenvalue one exactly
on vectors whose images lie in $V$, by equality of projection norms.
Thus the classical canonical-correlation calculation gives
\[
 d=\#\{i:\lambda_i=1\}
   =p+q-\rank\begin{pmatrix}I_p&C\\C^\top&I_q\end{pmatrix}.
\]
This also proves the rank formula before whitening by taking the
dimensions of the spans. A nonzero correlation can be strictly below one.
Marginals alone are insufficient. Take $X$ standard normal and let $Y$
be $X$ or an independent copy. The marginals are unchanged, while $d$
goes from one to zero. Even the joint covariance has limits. Put
$Y=(X^2-1)/\sqrt{2}$ or replace this $Y$ by an independent copy.
Both joint covariance matrices are the identity by symmetry. Only in
the first case can both models recover $Y$ with nonlinear heads.

For independent copies indexed by $1,2$, let $Z_U=X_1^\top X_2$ and
$Z_V=Y_1^\top Y_2$. These centered variables have covariance
$\tr(P_UP_V)=\sum_i\lambda_i$. Equality with $d$ holds exactly when
all the other $\lambda_i$ vanish. Indeed,
$\|P_UP_V-P_VP_U\|_F^2=2\sum_i\lambda_i(1-\lambda_i)$.
Here and below operators can be restricted to a finite ambient span.

\begin{theorem}[A common scalar assigned to each model]\label{commute}
Let a family of subspaces of a finite-dimensional real Hilbert space
$H$ contain $H$ and the orthogonal complement of each member.
There exist centered scalar variables $Z_U$ on one probability space
with $\Cov(Z_U,Z_V)=\dim(U\cap V)$ for all pairs if and only if the
projections commute pairwise. In the positive case one can take
jointly Gaussian variables.
\end{theorem}
\begin{proof}
The required covariances force $\E|Z_H-Z_U-Z_{U^\perp}|^2=0$.
Pairing this equality with $Z_V$ gives
$\dim V=\dim(V\cap U)+\dim(V\cap U^\perp)$.
The two summands split $V$ orthogonally, so $P_U$ preserves $V$
and by self-adjointness also $V^\perp$. Conversely, commuting
projections admit a common orthonormal eigenbasis. Sum the same
independent standard normals over the coordinates each space retains.
\end{proof}

\key{Six planes suffice to rule out a universal formula.}
In $\R^2\otimes\R^2$ take three distinct lines $l_i$ in $\R^2$.
Use $l_i\otimes\R^2$ on the left and $\R^2\otimes l_i$ on the right.
Two distinct planes on the same side are disjoint except for zero.
Each cross pair shares exactly $l_i\otimes l_j$. The intersection matrix
has diagonal blocks $2I_3$ and off-diagonal blocks of ones. It sends
$(1,1,1,-1,-1,-1)$ to its negative. A covariance matrix cannot do that.

This obstruction concerns equality with a common covariance. We next
permit a decoder to combine multiple readings.

\sephead{Observable determinants and the upper bounds}
For $j\ge1$ draw two independent lists of $j$ paired observations
$(X_i,Y_i)$ and $(X'_i,Y'_i)$. The models only use their own features.
Define the scalar
\[
 W_j(X)=\frac1{j!}\det [X_a^\top X'_b]_{a,b=1}^j
\]
and similarly $W_j(Y)$. Use the first $j$ positions of the same two
lists of length $m$ for all orders. Each observation enters linearly.
Centering and independence give zero means and
$\E W_j(X)W_k(Y)=0$ for $j\ne k$ by conditioning on a surplus observation.

\begin{lemma}[Exterior powers]\label{ext}
Set $e_0=1$. The $j$th elementary symmetric
function of the $\lambda_i$ is given, for $1\le j\le m$, by
\[
 e_j=\E W_j(X)W_j(Y)=\sum_{|I|=|J|=j}\det(C_{I,J})^2.
\]
\end{lemma}
\begin{proof}
Expand both Gram determinants by Cauchy--Binet. For fixed coordinate
sets $I,J$, expand the two unprimed determinants by permutations.
Independent rows give
$\E[\det X_{:,I}\det Y_{:,J}]=j!\det C_{I,J}$.
The primed rows give the same factor independently. The factorials
cancel. The sum of the squared minors is the squared Frobenius norm
of the exterior power $\bigwedge^j C$. Its singular values are the
products of $j$ distinct singular values, by applying the singular
value decomposition on exterior powers. All integrals are finite by
independence across rows and the second moment assumption.
\end{proof}

To measure $\sum_{k=1}^m a_k e_k$ in one query, pair
$\sum_k W_k(X)$ with $\sum_k a_k W_k(Y)$. The decoder can add any
known constant. In particular define
\[
 P(z)=\prod_{i=1}^m(z+1-\lambda_i)
     =\sum_{k=0}^m(-1)^k e_k(1+z)^{m-k}
     =\sum_{j=0}^m b_j z^j .
\]
All coefficients are nonnegative. Exactly $d$ factors equal $z$, and
all remaining factors have strictly positive constant term. Consequently
\[
 \boxed{\quad b_j=\sum_{k=0}^{m-j}(-1)^k{m-k\choose j}e_k>0
         \quad\Longleftrightarrow\quad d\le j.\quad}
\]
One covariance answers any threshold question. Simultaneous readings of
$e_1,\ldots,e_m$ determine the full spectrum. Binary search recovers $d$
in $\lceil\log_2(m+1)\rceil$ rounds. For any $s$ parallel queries, split
the ordered possibilities into $s+1$ consecutive blocks of sizes differing
by at most one and test their internal boundaries.

\sephead{How many smooth measurements are necessary?}\label{flag}
\begin{theorem}[Sharp tradeoff across rounds]\label{rounds}
With $s_i$ scalar queries in round $i$, decided from earlier rounds,
exact recovery of $d$ for all models is possible precisely when
\[
                    \prod_{i=1}^t (s_i+1)\ \ge\ m+1.
\]
For necessity even arbitrary scalar replies that are $C^1$ on the
test family below are allowed. The same conclusion holds for polynomial
covariance probes. No gap is assumed.
\end{theorem}
\begin{proof}
The threshold construction on page 3 leaves at most
$\lceil(m+1)/\prod_i(s_i+1)\rceil$ possibilities, since integer ceilings
compose under division by positive integers.

For the converse use independent standard normals $Z_i,N_i$ and
\[
 X_i=Z_i,\qquad Y_i=(1-x_i)Z_i+\sqrt{2x_i-x_i^2}\,N_i,
 \qquad 0\le x_i<\epsilon<1,\qquad 1\le i\le m .
\]
Pad the larger model with independent normals. The marginals are fixed.
The overlap counts zero coordinates. Polynomial population readings are
polynomials in $x$ by Gaussian moment pairing, including degenerate
boundary values.

We maintain a family with a common transcript, parameterized by
$[0,\eta)^{n-1}$, on which the $n$ faces
$F_j=\{u_1=\cdots=u_j=0\}$, $0\le j<n$, have different target
values on their interiors (all remaining coordinates positive).
Initially $n=m+1$. Parameterizations extend $C^1$ locally.

Fix a batch of $s$ replies $f$. On each $F_j$ let $r_j$ be the maximum
rank of the derivative of $f$ restricted to that face, taking rank zero
at a point face. By continuity the same maximum occurs in its interior.
The $r_j$ decrease weakly, so some consecutive block $a,\ldots,b$
of length at least $\lceil n/(s+1)\rceil$ has constant maximum $r$.

Choose an interior point of $F_b$ attaining $r$. Pick $r$ output
components and $r$ coordinates after $b$ giving an invertible minor.
In $F_a$, let coordinates $a+1,\ldots,b$ vary in a small nonnegative
box. Solve for the chosen $r$ coordinates with those output components
fixed, freezing all other coordinates after $b$. The implicit function
theorem keeps the solved coordinates positive. Along this graph every
other output is constant. Indeed its differential on $F_a$ lies in
the span of the chosen differentials, since the rank is at most $r$
and the minor persists. Integrate along line segments in the parameter
box. For $r=0$ no solving is needed. The new box preserves all $b-a+1$
face values on a single reply. In particular the $j$th new open face
maps into the relative interior of $F_{a+j}$, since all coordinates
after $b$ stay positive. Iteration proves necessity.
\end{proof}

\sephead{The width needed to reconstruct both models}
Let a shared representation consist of at most $b$ centered scalar
features on the same probability space. Each model fits its own linear
decoder. Let $L_b$ be the minimum \emph{sum} of the two mean squared
reconstruction errors for the whitened targets. The scalar features
may be arbitrary square-integrable functions. It suffices to use
linear mixtures of the two models' features. A prescribed architecture
or separate access to each view can restrict this feasible set.

\begin{prop}[Width and the entire error curve]\label{budget}
Let $\mu_1\ge\cdots\ge\mu_{p+q}$ be the sorted list consisting of
$1+\sigma_i$ and $1-\sigma_i$ for $1\le i\le m$, together with $|p-q|$
ones. Then
\[
 L_b=\sum_{j>b}\mu_j,\qquad
 b_{\rm lossless}=p+q-d,\qquad
 \Gamma_b=L_b-(p-b)_+-(q-b)_+ .
\]
Here $\Gamma_b$ is the additional cost relative to giving each model a
separate budget $b$. Recovering all $L_b$ takes exactly $m$ queries
even with sequential feedback in the model of Theorem~\ref{rounds}.
\end{prop}
\begin{proof}
For a code span $W$ the total captured energy is
$\tr(P_W(P_U+P_V))$ by least squares. The leading eigenvectors of
$P_U+P_V$ maximize this trace. Its nonzero spectrum is that of the
block Gram matrix on page 2, by interchanging a synthesis operator
and its adjoint. The singular value decomposition of $C$ gives the
stated list. The private optima follow by projecting onto each target
alone. The upper query bound follows from Lemma~\ref{ext}.

The differences $L_{b-1}-L_b$ recover the whole sorted spectrum. On
the open chamber $0<x_1<\cdots<x_m<\epsilon$ of the test family this
recovers $x$ itself. For each fixed-history scalar query on the current
open parameter patch, pass to a smaller patch with constant response
if possible. Otherwise its derivative is nonzero somewhere, and a
level set there has a $C^1$ patch of dimension one less. Starting
with $m$ parameters, fewer than $m$ queries leave positive dimension.
This argument also works for a batch by processing its replies in order.
\end{proof}

\key{Two different ambiguities.} Take $p=q=2$.
The spectra of squared correlations $(1,0)$ and $(1/2,1/2)$ agree in
their first reading $e_1=1$ but have $d=1$ and $0$. Their second
readings $e_2$ are $0$ and $1/4$. In contrast, $(1,0)$ and $(1,0.81)$
both have $d=1$ but give $L_2=1$ and $0.1$. A single integer cannot
price every budget. This calculation specializes the shared versus
private objective of Tensor Geometry~\cite{tg} to linear decoders.

\key{Almost shared signals.} Fix $0\le\tau<1$. The largest dimension of
a subspace $S\subset U$ on which every $f$ admits a linear prediction
from $Y$ with squared error at most $\tau\|f\|^2$ is
$d_\tau=\#\{i:\sigma_i\ge\sqrt{1-\tau}\}$.
Indeed the best prediction is $P_V f$. In $X$ coordinates its squared
error is the quadratic form $I_p-CC^\top$. The min--max principle gives
the count, symmetric in the two models. At $\tau=0$ this recovers $d$.

\sephead{What precision buys}
Suppose a known $0<\delta\le1$ separates every $\lambda_i<1$ from
one by at least $\delta$. This is a gap in \emph{squared} canonical
correlation. It must be justified externally for an exact guarantee.

\begin{prop}[One signed covariance under a gap]\label{gap}
For $0<t<1$ put $a=\delta+(1-\delta)t$. The attainable values of
\[
 D(t)=\sum_{k=0}^m (t-1)^k e_k
     =\prod_{i=1}^m(1-(1-t)\lambda_i)
\]
at dimension $d$ form the entire interval
$I_d=[t^d a^{m-d},t^d]$. For this scalar and an absolute error bound
$\eta$, uniform recovery is possible exactly when
\[
 2\eta< \min_{0\le d<m} t^d(a^{m-d}-t).
\]
In exact arithmetic one query always suffices, for instance with
$t=\delta^m/2$.
\end{prop}
\begin{proof}
Each shared factor contributes $t$. Each other factor ranges
independently over $[a,1]$. Every such spectrum is realized by
independent pairs of standard normals with correlations
$\sqrt{\lambda_i}$ and independent padding. Varying all remaining
factors together fills the interval. The endpoints decrease with $d$,
so the stated condition is exactly the disjointness of the closed
intervals enlarged by $\eta$. A common point yields indistinguishable
replies. The constant one is known and the other coefficients give
one covariance using different weights on the two sides. The proposed
$t$ is smaller than $a^m$. Zero queries cannot distinguish the
independent and identical cases for the first $m$ features.
\end{proof}

\key{Conditioning.} At $m=8$ and $\delta=1/2$, this choice gives
$t=1/512$. Just the separation between $d=7$ and $8$ is
$t^7(a-t)<2^{-64}$. Losing precision in a signed sum can erase the
answer. Page 8 gives another query with a larger separation.
A threshold query on page 3 has more favorable signal in some
regimes. If $b_j>0$, then $b_j\ge\delta^{m-j}$ by selecting $m-j$
nonzero constant factors. Its individual weights can still be large.

\key{Without a gap.} No finite worst-case protocol with these continuous
replies tolerates a fixed positive adversarial error in each reply.
Follow its exact path at $x=0$. For sufficiently small positive
$x_i$, all the finitely many queries on this same path have values
within the error tolerance by continuity. Returning the old transcript
is then allowed, although the dimension changed from $m$ to zero.
This is a statement about perturbed population replies.

\key{If the matrix is accessible.} Given $\|\widehat C-C\|_{\rm op}\le h$,
write $N(v)$ for the number of estimated singular values at least $v$.
The singular value perturbation inequality gives
\[
 N(\sqrt{1-\tau}+h)\le d_\tau\le N(\sqrt{1-\tau}-h).
\]
With the stated gap, counting at $(1+\sqrt{1-\delta})/2$ gives $d$
exactly if $2h<1-\sqrt{1-\delta}$. This uses the entire cross matrix.

\sephead{What a sample of activations can establish}
\key{If activations are available.} For $n$ paired examples center the
two data matrices $A,B$ by columns. Their column spans in $\R^n$ are
the empirical signal spaces. Orthogonal bases $Q_A,Q_B$ give sample
canonical correlations from $Q_A^\top Q_B$. The sample overlap is
\[
 \rank A+\rank B-\rank[A\ B]\ \ge\
 \max(0,\rank A+\rank B-n+1).
\]
The last dimension is lost to centering. For a jointly Gaussian model
of population joint rank $r$, the centered joint sample matrix has rank
$\min(n-1,r)$ almost surely. Indeed an orthogonal rotation in the sample
axis removes one row and leaves $n-1$ independent Gaussian rows
on the support. A maximal minor is nonzero almost surely by absolute
continuity on that support. The argument applies to each marginal.
Two independent eight-dimensional Gaussian encoders sampled on twelve
examples therefore appear to share five dimensions. This is the
high-width CCA issue discussed in~\cite{kornblith}.

\key{Sampling error.} Assume known population means and whitening maps.
Use $n$ independent pairs to estimate $C$ by the average of $X_iY_i^\top$.
If $\|X\|\le R_X$ and $\|Y\|\le R_Y$, independence gives
\[
 \E\|\widehat C-C\|_F^2=\frac{\E\|XY^\top-C\|_F^2}{n}\le\frac{R_X^2R_Y^2}{n}.
\]
Since the operator norm is at most the Frobenius norm, Markov's
inequality permits $h=R_X R_Y/\sqrt{n\alpha}$ on page 6 with probability
at least $1-\alpha$. Estimating the whitening maps adds another error.

\key{If only the scalar probes are available.} Suppose whitening is
fixed at the population value and $\|X\|\le R_X,\|Y\|\le R_Y$ almost
surely. For $N$ independent blocks of $2m$ pairs, average the products
$W_j(X)W_j(Y)$ to estimate $e_j$. For $0<\alpha<1$, simultaneously
over $1\le j\le m$, with probability at least $1-\alpha$,
\[
 |\widehat e_j-e_j|\le h_j=
 \frac{(R_X R_Y)^{2j}}{(j!)^2}
 \sqrt{\frac{2\log(2m/\alpha)}{N}} .
\]
Indeed the determinant is an inner product of exterior products, so
$|W_j(X)|\le R_X^{2j}/j!$. Apply Hoeffding's inequality and a union
bound. For a threshold reading $b_j$ the error is at most
$\sum_{k=1}^{m-j}{m-k\choose j}h_k$. Retain all dimensions compatible
with these intervals and the gap test on page 6. Empty or multiple
answers require further checks. This bound is conservative and uses
all orders. It does not prove a logarithmic sample complexity.

\key{Measurement noise.} A correlated latent factor and an exactly
shared observed direction are different. If $X=S+\xi$ and $Y=S+\zeta$
for independent standard normals, the whitened correlation is $1/2$
and $d=0$. With two independent recordings of each \emph{signal},
cross-recording covariance recovers its clean covariance if noise
is centered and uncorrelated with the signals and across recordings.
Cross-model covariance also needs vanishing cross-noise terms.
Whiten the recovered signal covariances before applying page 2.
No such noise structure follows just from paired activations.

\sephead{What symmetries do the shared signals have?}
Suppose the same input transformation acts on both models. A reflection,
for example, may preserve some features and reverse the sign of others.
Can we count the shared signals of each kind?

\key{A different scalar measurement.} Put $A=CC^\top$. For a fixed real
$p\times p$ matrix $B$ and $r\ge1$, draw $2r$ independent paired examples.
The following two scalars are centered, since each row occurs once:
\[
 F_X=(X_{2r}^\top B X_1)\prod_{i=1}^{r-1} X_{2i}^\top X_{2i+1},
 \qquad F_Y=\prod_{i=1}^{r}Y_{2i-1}^\top Y_{2i}.
\]
Their covariance is $\tr(BA^r)$. Indeed the product is the trace of
$B\prod_{i=1}^r (X_{2i-1}Y_{2i-1}^\top)(Y_{2i}X_{2i}^\top)$.
Take expectations in order. For $B=I$, a gap as on page 6 gives
$0\le\tr(A^r)-d\le m(1-\delta)^r$. Rounding recovers $d$ if this bound
plus the absolute measurement error is below $1/2$. Sampling can remain
expensive. With independent models and $B=I$, disjoint row pairs give
$\E F_X^2=p^r$ and $\E F_Y^2=q^r$ by whitening. Hence
$\operatorname{Var}(F_X F_Y)=(pq)^r$ even when the answer is zero.

\begin{theorem}[Counting shared signals by symmetry]\label{symmetry}
Let a finite group $G$ act orthogonally on the signal space, preserving
$U,V$, with known matrices $R_X(g)$ on $U$ in the whitened basis.
Write $W=U\cap V$. For each irreducible complex character $\chi$ put
\[
 B_\chi=|G|^{-1}\sum_{g\in G}\operatorname{Re}\chi(g)\,R_X(g).
\]
Then $\tr(B_\chi A^r)$ differs from the multiplicity of $\chi$ in
$W_{\mathbb C}$ by at most $m(1-\delta)^r$ under the gap assumption.
With no known gap the multiplicities are still obtainable by finitely
many exact covariance queries.
\end{theorem}
\begin{proof}
The projections commute with the group action. On $U$, the compression
of $P_V$ is $A$, so every eigenspace is invariant. The one-eigenspace
is $W$ in these coordinates. On each eigenspace the trace of $B_\chi$
is its multiplicity by character orthogonality~\cite[Sec.~4.5]{etingof}.
Taking real parts is valid because the action is real and multiplicities
are integers. A positive eigenvalue contributes that multiplicity times
its $r$th power. The total positive eigenspace has dimension at most $m$.

For exact recovery use the $e_j$ to form $h(t)=\prod_{\lambda_i<1}(t-\lambda_i)$
by removing all factors $t-1$ from $\prod_i(t-\lambda_i)$.
Then $A h(A)/h(1)$ projects onto $W$, including when $p>q$.
Expand the polynomial and apply the trace identity to each positive power.
Finally the minimal lossless code has character
$\chi_U+\chi_V-\chi_W$ by the addition map $U\oplus V\to U+V$.
\end{proof}

\sephead{The arithmetic connection and its boundary}
OpenAI's arithmetic paper~\cite[Secs.~13--14]{openai} takes matched
weighted readings of poles and residues of logarithmic derivatives at
a random height. In its Gaussian limit for abelian varieties over
$\mathbb Q$, the Hermitian covariance is the rank of the group of
rational homomorphisms. Here is the linear algebra that explains
which part of that statement can be transported.

In a split semisimple category with simple complex objects $S_i$,
scalar endomorphisms of simples and no maps between different
simples, let $A=\bigoplus_i S_i^{a_i}$ and $B=\bigoplus_i S_i^{b_i}$.
Block matrices give $\dim_{\mathbb C}\operatorname{Hom}(A,B)=\sum_i a_i b_i$.
Consequently $G_A=\sum_i a_i Z_i$, for common independent standard
complex Gaussians, realizes the pairing. The arithmetic result obtains
such a law from observable arithmetic data. The block calculation alone
does not construct those observations.

For commuting model projections the common coordinate indicators are
zero or one, so the same dot product counts the shared coordinates.
For general projections six planes already violate positivity. Even
ordinary linear maps between vector spaces have dimension $pq$,
independent of $d$. We use a family of exterior powers to recover
the missing integer. The arithmetic analogy supplies the question.
No step assumes an arithmetic model of a neural network.

For example, let reflection negate two independent standard normals.
The two sign representations have a one-dimensional space of equivariant
maps, yet their signal spaces intersect only at zero. The measurement
on page 8 counts the copies actually shared on paired inputs.

\key{Literature and scope.} Principal angles, CCA, subspace kernels
and feature comparisons are established tools~\cite{wolf,svcca,kornblith}.
The determinants use classical Cauchy--Binet identities. Adaptive
continuous measurements can also give large gains for approximate
vector reconstruction~\cite{knu}. Our target is an exact integer and
each fixed-history reply is smooth on a nested family. The specific
claims to compare further are the batch tradeoff, its realization by
paired determinant probes and the difference from recovering the whole
error curve. No priority claim is made.

\key{From an exact observation to a finite table.}
The injectivity needed on the next page is stronger than agreement
of the two marginal distributions. It means the entire span of
both feature lists and the constant survives evaluation. The kernel
of the addition map $(f,g)\mapsto f+g$ then survives as well. This
kernel consists of the pairs $(w,-w)$ for $w\in W$. It distinguishes
two copies of a representation from the same signal occurring twice.

If a finite group acts, the multiplicity of a simple type $S_\pi$
in this kernel equals $\dim_{\mathbb C}\operatorname{Hom}_G(S_\pi,W_{\mathbb C})$.
The common Gaussian construction above recovers this integer as a
covariance, the cycle on page 8 obtains it from model moments, and
page~\pageref{orbit} shows when observed orbit rows determine it exactly.
The quantity priced by the budget is the sum of these multiplicities
weighted by the dimensions of the types. This sum is $d$, the number
of coordinates saved at zero error.

\sephead{How many paired examples suffice?}\label{sample}
Fix two encoders before sampling. We now see both vectors on each
of $n$ fresh independent inputs. Population means, ranks and whitening
maps can all be unknown. The rows are exact. All dimensions describe
signals under this input distribution.

Use raw features $X_0,Y_0$. Let $H=\operatorname{span}(1,U,V)$, so
$D=\dim H=1+r$, where $r=p+q-d$. Choose an orthonormal basis starting
with the constant one. Its values on an input form a column $z$.
Then $\E zz^\top=I_D$. Our only size assumption is
\[
 \|z\|^2=\sup_{0\ne f\in H}\frac{|f(\text{input})|^2}{\E f^2}
 \le K \quad\text{almost surely}.
\]
Use fixed representatives of the finite basis, ignoring null sets.
The equality follows from Cauchy--Schwarz with equality in the direction
$z$. The bound is basis independent and $K\ge D$. A signal supported
on an event of probability $w$ forces $K\ge1/w$. This is a bound on
the \emph{joint} space, including small differences between models.

\begin{theorem}[No spectral gap needed for noiseless rank]\label{samplethm}
For $n\ge1$ and $K>1$, with failure probability at most
\[
                      r(1-1/K)^{n-1},
\]
evaluation on the sample is injective on $H$. On this event the two
centered sample matrices $A,B$ recover the exact overlap by
$\widehat d=\rank A+\rank B-\rank[A\ B]$. The sample minimum lossless
width is also exact. For a prescribed failure probability $\alpha$,
one can use $n\ge1+K\log(r/\alpha)$ when $r\ge1$, or replace $r$ by a
known upper bound.
\end{theorem}
\begin{proof}
The first row has a nonzero constant coordinate and leaves $r$ missing
directions. Given the previous rows, let $P$ project onto the missing
space, of dimension $k$. A fresh row has $\E\|Pz\|^2=k$ conditionally.
Since its squared norm is bounded by $K$, it increases rank with
probability at least $k/K$. The expected deficit contracts by the factor
$1-1/K$. Iterate and use that any positive deficit is at least one.

Sample centering amounts to passing to the quotient by the constant
column. On the injectivity event only constant signals can evaluate
to constants. Thus the induced map on this quotient preserves the
dimensions of $U,V$ and their sum. Subtraction gives the claim.
\end{proof}

If $r=0$ the conclusion is automatic. The waiting time for full rank
is also dominated by one plus a sum of independent geometric waiting
times with success probabilities $k/K$, $k=r,\ldots,1$. Couple each
rank trial to a uniform draw, counting every draw below $k/K$ as a
guaranteed success. For the uniform law on $D$ atoms with $H$ all
functions, $K=D$ and this is exactly the coupon collector.

\sephead{A lower bound even with known marginals}\label{minimax}
Could one recover just the shared count without waiting for the
whole span? Let $p=q=m$ and $K\ge2m+1$. Let $R_n$ be the smallest
worst-case probability of an incorrect count over all joint laws with
the bound on page~\pageref{sample}. An estimator may know both marginal
laws and use extra randomness.

\begin{theorem}[Hidden choices in rare rows]\label{hard}
Set $u=m(1-1/(K-1))^n$. Then
\[
 \frac{u}{2(1+u)}\le R_n\le\min\{1,2m(1-1/K)^{n-1}\}.
\]
The lower bound holds when every squared canonical correlation is zero
or one. As $m\to\infty$, for fixed $0<c<1$, $R_n\to1$ if
$n\le(1-c)K\log m$, and $R_n\to0$ if $n\ge(1+c)K\log m$.
\end{theorem}
\begin{proof}
Theorem~\ref{samplethm} gives the upper bound. Fix hidden bits $b_i$.
For each $i=1,\ldots,m$, give each of the following two slots probability
$w=1/(K-1)$. Use a fresh fair sign $s$ and put the remaining mass at zero:
\[
 (s e_i,s e_i),\qquad (s e_i,(-1)^{b_i}s e_i).
\]
Both marginals have covariance $2w I$ and their full distributions
are fixed. The cross matrix after whitening is diagonal with entries
$1-b_i$, hence $d=m-\sum b_i$. Within a coordinate pair the occupied
directions are orthogonal. A signed direction of total mass $v$ adds
$1/v$ to the squared evaluation norm at its atoms, by whitening that
direction. Here $v=w$ or $2w$, so the constant included gives at most $K$.

Take independent fair bits and even tell the estimator each sampled
slot. If $M$ second slots were never sampled, their bits remain independent
and fair. The best conditional success probability is the largest mass of
a $\operatorname{Bin}(M,1/2)$ variable. For $M>0$ it is at most $1/2$,
and it tends to zero as $M$ grows. We have $\E M=u$. Distinct missing
indicators have nonpositive covariance since $(1-2w)^n\le(1-w)^{2n}$.
Thus $\operatorname{Var}M\le u$ and Cauchy--Schwarz gives
$\Pr(M>0)\ge u/(1+u)$. The average error lower bounds worst-case error.
Below the stated threshold $\log u\ge[1-(1-c)K/(K-2)]\log m$
by $\log(1-w)\ge-w/(1-w)$, so $u\to\infty$. Chebyshev's
inequality then gives $M\to\infty$ in probability. Above it the upper
bound vanishes.
\end{proof}

This family also forces the lower bound for any fixed $d_\tau$,
$0\le\tau<1$, and for estimating the sharing cost $\Gamma_m=m-d$
within strictly less than $1/2$. Without a joint size bound, even
scalar fair signs $X$ and $Y=X$ versus $Y=X$ with a rare independent
sign flip have indistinguishable samples with high probability.

\sephead{Estimating the price of sharing at every width}\label{relative}
The singular values below are ordered from largest to smallest.
Write $a_i=1-\sigma_i^2$. Hats use sample centering and separate
sample whitening on the \emph{same} rows. All mean squared errors
are sums over the two whitened targets, averaged over examples.

\begin{theorem}[A common relative bound]\label{prices}
Suppose the empirical moment $M=n^{-1}\sum_j z_jz_j^\top$ from
page~\pageref{sample} satisfies $lI\preceq M\preceq hI$ with $l>0$.
Set $R=h/l$. Simultaneously for every $i$ and width $b$, each
population quantity $v$ below and its empirical analogue satisfy
\[
 v/R\le\widehat v\le Rv,\qquad
 v\in\{a_i,\ 1-\sigma_i,\ L_b,\ \Gamma_b\}.
\]
Thus $\#\{i:\widehat a_i\le\tau/R\}\le d_\tau\le
\#\{i:\widehat a_i\le R\tau\}$. Every exact zero is preserved.
\end{theorem}
\begin{proof}
Every $f\in H$ has empirical squared norm between $l$ and $h$ times
its population value. Minimizing over the subtracted constant preserves
both inequalities for variances. For $0\ne f\in U$ apply them to
\[
 \frac{\min_{g\in V}\operatorname{Var}(f-g)}{\operatorname{Var}f}.
\]
This ratio changes by factors in $[1/R,R]$. In population whitened
coordinates its matrix is $I-CC^\top$. The same calculation holds in
sample coordinates. The min--max principle gives the result for the
$m$ smallest eigenvalues, including any ties.

Apply the same argument on the external direct sum $U\oplus V$ to
$\operatorname{Var}(f+g)/(\operatorname{Var}f+\operatorname{Var}g)$.
The ordered eigenvalues are the list on page 5, hence each $1-\sigma_i$
and each tail sum $L_b$ has the bound. For $0\le b\le p+q$ the explicit
tail gives
\[
 \Gamma_b=\sum_{i=1}^{\min(b,p,q,p+q-b)}(1-\sigma_i).
\]
Indeed up to $m$ one removes leading terms $1+\sigma_i$, then unit
terms up to $\max(p,q)$, then the largest remaining $1-\sigma_i$.
The nonnegative sum proves the relative bound even for a tiny price.
Larger widths have zero loss and price.
\end{proof}

For independent rows and $0<\epsilon<1$, matrix Chernoff~\cite{tropp}
gives $l=1-\epsilon,h=1+\epsilon$ except with probability at most
$2D\exp(-n\epsilon^2/(3K))$. Indeed each outer product is positive,
bounded by $KI$ and has mean $I$. This statement uses the unknown
population basis only for analysis. A threshold with no margin can
remain ambiguous. The assertion concerns the optimum in each metric,
not out-of-sample performance of one learned decoder.

\sephead{What one input and all its transforms can reveal}\label{orbit}
Suppose a finite group $G$ preserves the input distribution and acts on
the inputs. Assume $U$ and $V$ are invariant under its induced action.
Include the constant and complexify. In orthonormal coordinates write
\[
 H_{\mathbb C}=\bigoplus_\pi S_\pi\otimes\mathbb C^{m_\pi},
 \qquad a_\pi=\dim S_\pi .
\]
Here the $S_\pi$ are distinct irreducible representations. We count
independent \emph{base inputs}. One base input permits evaluation of
both models on its entire orbit, costing up to $|G|$ paired evaluations.
Within one orbit the rows can be fully dependent.

\begin{theorem}[Recovering all shared symmetry counts]\label{orbitthm}
For one base input $x$ let $T_x=|G|^{-1}\sum_{g\in G}z(gx)z(gx)^*$.
In this decomposition $T_x=\bigoplus_\pi I_{a_\pi}\otimes B_\pi(x)$.
For each appearing type let $K_\pi$ bound $\|B_\pi(x)\|_{\rm op}$
almost surely. One may take $K_\pi=K/a_\pi$.
With $n\ge1$ independent base inputs, the probability of losing
any direction is at most
\[
                  \sum_{\pi:m_\pi>0} m_\pi(1-1/K_\pi)^n.
\]
On success the empirical intersection with its induced action has
the same character as $W=U\cap V$. Hence the multiplicity of every
type of shared signal and the character of the minimum lossless
representation are recovered simultaneously.
\end{theorem}
\begin{proof}
Work in a real orthonormal basis before complexifying. The rows transform
by orthogonal matrices, so orbit averaging commutes with the action.
Schur's lemma gives the blocks. They are positive with mean identity by
invariance. Since $\tr T_x\le K$, we have
$a_\pi\|B_\pi\|\le a_\pi\tr B_\pi\le K$.

For a given type let $P$ project onto the kernel of the previous sum
of blocks, of dimension $k$. Adding $B$ reduces $k$ by the rank of
$PBP$ on this kernel, since positive matrices have additive sums with
kernel equal to the intersection of their kernels. This rank is at
least $\tr(PBP)/K_\pi$. Its conditional expectation is therefore at
least $k/K_\pi$. Iterate from $m_\pi$ and sum failure probabilities.
On full rank the evaluation map is injective and equivariant for the
permutation action on orbit rows. Passing to the quotient by constants
preserves this property, so the two images intersect exactly in the
image of $W$. The addition map gives the lossless character on page 8.
\end{proof}

\key{An example attaining the bound.} Take two equally likely copies
of a uniform three-point set. Let $S_3$ permute the three points in
both copies. Use the constant and the two copies of the zero-sum
plane, one supported on each triple. The plane is irreducible since
subtracting a transposed vector produces a nonzero multiple of a
coordinate difference, whose permutations span the plane.
The constant block is $1$. The plane block is $2$ on the chosen copy
and $0$ on the other by averaging. One loses a direction exactly when
all $n$ inputs fall in one copy, with probability $2(1/2)^n$.
Counting transformed inputs as independent would give the wrong law.

\sephead{Two networks trained on handwritten digits}\label{digits}
\key{What the experiment tests.} We fix the uniform law on the 10,000
official MNIST test images~\cite{mnist}. This finite population lets us
check all outputs. Statements about exact ranks concern these computed
tables. Generalization to future handwriting is a separate question.

Two classifiers were trained from scratch on disjoint random halves
of the 60,000 training images. Both used cross-entropy, Adam at 0.003,
batches of 256 and six epochs. Images were flattened and divided by
255. No early stopping was used. We retained the last hidden layer.
\begin{center}
\begin{tabular}{@{}llrr@{}}
\toprule
Model & Hidden layers & Retained width & Test accuracy\\
\midrule
A & 64, leaky ReLU (slope 0.05) & 64 & 95.88\%\\
B & 96 then 48, tanh & 48 & 96.79\%\\
\bottomrule
\end{tabular}
\end{center}
The first control randomly permutes the second table. The second
appends three common pixel sums to both original tables. For row $i$
and column $j$ starting at zero, the weights are $1,2i-27,2j-27$.
These are supplied features, not learned discoveries.
\begin{center}
\begin{tabular}{@{}lrrrrrr@{}}
\toprule
Pairs & $d$ & $d_{.10}$ & $d_{.20}$ & $d_{.30}$ & $\sigma_1$ & $\Gamma_{48}$\\
\midrule
Matched & 0 & 4 & 7 & 10 & 0.9700 & 23.189\\
Shuffled & 0 & 0 & 0 & 0 & 0.1498 & 44.560\\
Three shared inputs & 3 & 7 & 10 & 13 & 1.0000 & 20.543\\
\bottomrule
\end{tabular}
\end{center}
The predicted dimension thresholds are descriptive. A tolerance
of 0.10 allows at most 10\% residual variance for \emph{every}
direction in the selected space. Perfect duplication is unnecessary
for a fall in compression cost. At width 48 the matched price is
48.0\% lower than in the single shuffled control.

\key{Rank checks.} The first 113 rows of each original or shuffled
joint table, with the intercept, give a nonsingular square minor.
Including each common feature once gives order 116. We reduced exact
binary floating-point values modulo the odd prime 65521 using their
power-of-two denominators. Full rank there implies full rank over the
rationals. The three duplicated columns give matching upper bounds.
The nonzero tolerances and errors above are numerical estimates.

\key{A symmetry control.} For each image $x$ and horizontal reflection
$F$, split a hidden output $h$ into $(h(x)\pm h(Fx))/2$.
Take both signs of the odd block with equal probability, keeping the
even block fixed. Append the two even pixel sums and the one odd sum.
Full affine minors of orders 115 and 114 respectively establish exactly
two shared even and one shared odd direction. The two halves are
orthogonal by sign averaging. This construction tests the counting
rule without assuming either trained network is itself equivariant.

\sephead{How conservative is the sample guarantee?}\label{caps}
\key{Fresh draws from the finite table.} The joint affine space of
the unmodified features has dimension 113. Its maximum squared
evaluation norm is about 336.104. The certificate below proves
that $K=337$ is a valid cap. Theorem~\ref{samplethm}
gives $112(336/337)^{2596}<0.05$. Thus 2,597 independent draws with
replacement suffice for 95\% recovery. The guarantee uses a population
bound obtained from the full table and is deliberately conservative.
\begin{center}
\begin{tabular}{@{}lrrrrrr@{}}
\toprule
Draws &112&113&128&256&512&2,597\\
\midrule
Correct counts in 24 runs&0&11&24&24&24&24\\
\bottomrule
\end{tabular}
\end{center}
All 24 runs per size matched the indicator of at least 113 distinct
rows. The trials give no universal cutoff at 128. With 112 draws the
centered data have room for only 111 independent coordinates.

\key{A check on unseen rows.} On a fixed random half of the 10,000
images we fitted means, whitening maps and the leading joint principal
components. We applied these same maps and linear reconstructions to
the other half. The table gives total mean squared errors.
\begin{center}
\begin{tabular}{@{}lrrrrrr@{}}
\toprule
Width &16&32&48&64&80&96\\
\midrule
First half, optimum &82.26&58.29&38.96&22.96&10.29&2.26\\
Second half, frozen code &82.63&58.93&40.02&23.87&10.80&2.37\\
\bottomrule
\end{tabular}
\end{center}
For a different comparison, the first-half moment in the full table
basis had condition number 1.606 (rounded). The largest relative change
in a positive optimal sharing cost between the half and full tables
was 2.95\% (rounded). Both calculations use one split.

\key{Checking the cap with integers.} Let $H_0$ be the table with
intercept, $N$ its row count and $D$ its column count. Propose a
whitening matrix by SVD. Round the table and the proposal to
$2^{-28}$ and $2^{-20}$ grids, obtaining $H_q,T_q$. Round $H_q T_q$
to a $2^{-18}$ grid to give $W$. The worst row error between $H_0T_q$
and $W$ is at most
$e=\sqrt D(2^{-29}\|T_q\|_F+2^{-19})$.
Let $g$ be the largest absolute row sum of $W^\top W/N-I$.
Then the smallest singular value of $H_0T_q/\sqrt N$ is at least
$\sqrt{1-g}-e\ge1-g-e$ by the Frobenius bound on the perturbation.
Positivity also certifies the change of basis is invertible.
Consequently a valid cap is
\[
 \left(\frac{\max_i\|W_{i,:}\|+e}{1-g-e}\right)^2 .
\]
The code bounds square roots upwards and checks integer product ranges.
It gives $e<0.000022$, $g<0.000349$ and a rational bound below 336.354.

\sephead{When does a near match count?}\label{samplegap}
At a $10\%$ error tolerance the networks on page~\pageref{digits}
share four directions. How hard would it be to recover that count
from a sample? A direction with error $9.99\%$ is much harder to
classify than one with error $2\%$. The relevant gap depends on
where we place the threshold.

Fix $0<\tau<1$ and $0<\Delta\le\min(\tau,1-\tau)$. Count
\[
 d_\tau=\#\{i:a_i\le\tau\},\qquad a_i=1-\sigma_i^2,
 \qquad |a_i-\tau|\ge\Delta\quad\text{for every }i.
\]
As in Theorem~\ref{hard}, take $p=q=m$, i.i.d. paired rows and
joint leverage at most $K\ge 2m+1$, including the constant. Write
$N$ for the least sample size at which some measurable rule returns
$d_\tau$ with error probability at most $\alpha$ uniformly over these
laws. Allow randomization. Write $N_{\rm marg}$ for the same problem
with both full marginal laws given. Throughout, $0<\alpha\le1/8$.

\key{The useful scale.} Measure the gap in $1-\sigma$, the price
per direction at width $m$. Define
\[
 r(x)=1-\sqrt{1-x},\qquad r_\pm=r(\tau\pm\Delta),\qquad
 b=\frac{r_++r_-}{2},\qquad
 \eta=\frac{r_+-r_-}{2b}\in(0,1].
\]
\begin{theorem}[Sample size for an approximate shared dimension]\label{gaprate}
If $m\ge2$ or $K\ge4$, then
\[
 \frac{K-1}{256\eta^2}\log\!\left(1+\frac{m}{6\alpha}\right)
 \le N_{\rm marg}\le N\le
 \left\lceil\frac{48K}{\eta^2}\log\frac{2(2m+1)}{\alpha}\right\rceil.
\]
The upper bound uses ordinary sample canonical correlations at the
original threshold, without knowing $\Delta$. In particular, up to
universal factors, both sample sizes are
\[
 \boxed{\displaystyle K\,\frac{\tau^2(1-\tau)}{\Delta^2}
                       \log\frac{m}{\alpha}.}
\]
\end{theorem}
Indeed $\tau/2\le b\le\tau$ since $x/2\le r(x)\le x$. Rationalization
gives $\eta^{-1}=b(\sqrt{1-\tau+\Delta}+\sqrt{1-\tau-\Delta})/\Delta$.
The sum of roots lies between $\sqrt{2(1-\tau)}$ and $2\sqrt{1-\tau}$.

As $\tau\to0$ with fixed $\Delta/\tau$, the cost has the order of the
exact count in Theorem~\ref{hard}. Near one, holding
$\Delta/(1-\tau)$ fixed costs an extra factor $1/(1-\tau)$.
There we have to distinguish weak correlations.

\sephead{Why thresholding works}\label{gapupper}
\begin{proof}[Proof of Theorem~\ref{gaprate}, upper bound]
Write $r_0=r(\tau)$. Convexity gives $b\ge r_0$, hence
$r_+=b(1+\eta)\ge r_0(1+\eta)$. On the other side,
\[
 \frac{r_0-r_-}{r_+-r_-}
 =\frac{\sqrt{1-\tau+\Delta}+\sqrt{1-\tau-\Delta}}
 {2(\sqrt{1-\tau+\Delta}+\sqrt{1-\tau})}\ge\frac14.
\]
Thus $r_-\le r_0(1-\eta/2)$. With $\epsilon=\eta/4$ and
$R=(1+\epsilon)/(1-\epsilon)$ we have
$R(1-\eta/2)<1$ and $R<1+\eta$. Consequently
\[
        Rr_-<r_0<r_+/R .
\]
Compute the sample correlations on the observed supports. If a sample rank drops, one may return zero. By Theorem~\ref{prices} and the matrix
Chernoff bound on page~\pageref{relative}, except with probability
at most $2(2m+1)\exp(-n\eta^2/(48K))$, ranks are preserved and
every $1-\widehat\sigma_i$ is within a factor $R$ of $1-\sigma_i$.
No direction can cross $r_0$. Counting at $r_0$ is exactly counting
at $\tau$ in squared prediction error.
\end{proof}

\key{Why use both losses?} Applying the relative bound only to
$1-\sigma_i^2$ would suggest a cost proportional to $\tau^2/\Delta^2$.
It misses the improvement near $\tau=1$. The two relative bounds
come from the same rows and the same event. No new measurement is
required.

\begin{proof}[Proof of Theorem~\ref{gaprate}, lower bound for $\eta>1/8$]
The residuals in Theorem~\ref{hard} are zero or one, so they obey
the gap and $d_\tau=d$. Its bound $u/(2(1+u))\le\alpha$ requires
\[
 n\ge\frac{\log(m(1-2\alpha)/(2\alpha))}
               {-\log(1-1/(K-1))}
   \ge (K-2)\log\frac{m(1-2\alpha)}{2\alpha}.
\]
Now $K-2\ge(K-1)/2$, $256\eta^2>4$, and $3x/8\ge 1+x/6$
for $x=m/\alpha\ge8$. This gives the claimed lower bound.
\end{proof}

\key{What changes for small gaps?} A rare coordinate can now be
seen many times and still be hard to classify. We will change the
frequency of two rotations within that coordinate. Each view
separately has exactly the same law for both rotations.

\sephead{A small change invisible in either view}\label{rotations}
\begin{proof}[Proof of Theorem~\ref{gaprate}, construction for $\eta\le1/8$]
Let $\ell=\max(1,\lfloor m/2\rfloor)$. Each row uses at most one
coordinate. Assign probability $v=3/(K-1)$ to each of the first
$\ell$ coordinates and $1/(K-1)$ to each of the others. Their total
is $(m+2\ell)/(K-1)\le1$ by the hypotheses. Put the remaining
probability at the zero pair. Inactive entries vanish. On any of the
last $m-\ell$ coordinates put the same fair sign on both sides.

For each $i\le\ell$ choose a fixed hidden label $e_i\in\{-1,1\}$.
When coordinate $i$ is drawn, sample a sign $S$ and an independent
uniform point $Z$ on the unit circle. Use
\[
 \Pr(S=s\mid i)=\frac{1+4e_i\eta s}{2},\qquad
 \rho_s=1-b(1-s/4),\qquad
 (X_i,Y_i)=\sqrt{2}\big(Z_1,\rho_s Z_1+\sqrt{1-\rho_s^2}\,Z_2\big).
\]
Each output is a projection onto a unit vector, scaled by $\sqrt2$.
By rotation invariance its law is independent of $s$. This fixes
both vector marginals across all label choices.

\key{The count.} Conditional on $i,s$ the covariance $A_s$ of the active pair has
diagonal entries one and off-diagonal entry $\rho_s$. Averaging
over $s$ gives $A(e_i)$ with off-diagonal entry $1-b(1-e_i\eta)$.
All cross-coordinate moments vanish and the means are zero. Separate
whitening cancels the slot masses. These off-diagonal entries are
nonnegative, so they are the canonical correlations on the first
$\ell$ coordinates. Label $+1$ gives residual $\tau-\Delta$,
label $-1$ gives $\tau+\Delta$. Every other residual is zero.

\key{The leverage.} On the sum and difference directions the
covariance ratios of $A_s$ to $A(e_i)$ are bounded respectively by
\[
 \frac{2-3b/4}{2-9b/8}\le\frac{10}{7},\qquad
 \frac{5/4}{7/8}=\frac{10}{7}.
\]
Here $b\le1$ and $\eta\le1/8$. For the observed column $x=(X_i,Y_i)^\top$
we have $x^\top A_s^{-1}x=2$ since $\|Z\|=1$. Its contribution to
leverage is at most $20/(7v)$, by inversion of
$A_s\preceq(10/7)A(e_i)$. A repeated sign on a remaining coordinate
contributes $K-1$. Adding one for the intercept respects $K$ in
every case.
\end{proof}

\sephead{A count must detect one changed coordinate}\label{testgap}
\begin{proof}[Proof of Theorem~\ref{gaprate}, conclusion]
Under $P_0$ take every label positive. Under $P_i$ change only label
$i$. The counts are $m$ and $m-1$. Reveal even the slot, the sign
and the circle draw. Any rule using just the pair can still be run
in this more informative experiment.

Let $L_i$ be the likelihood ratio for one such draw under $P_i$
relative to $P_0$. It differs from one only in slot $i$. Within
that slot the two sign probabilities are interchanged. Thus
\[
 D_0=\E_0(L_i-1)^2
 =v\,\frac{4(4\eta)^2}{1-(4\eta)^2}
 \le \frac{256\eta^2}{K-1},\qquad
 \E_0 L_i L_j=1\quad(i\ne j).
\]
For the latter equality, the two centered ratios have disjoint
supports. Choose one changed index uniformly \emph{once for the
entire sample}. For $Q=\ell^{-1}\sum_i P_i^{\otimes n}$, independence
within each alternative gives
\[
 \chi^2(Q,P_0^{\otimes n})
 =\E_0\left(\frac1\ell\sum_i\prod_{j=1}^n L_i^{(j)}-1\right)^2
 =\frac{(1+D_0)^n-1}{\ell}.
\]
The event $A$ that the answer differs from $m$ has probability
$p_0\le\alpha$ under the null and at least $1-\alpha$ under $Q$.
Including an independent random seed does not change the divergence.
Cauchy--Schwarz with the centered event indicator yields
\[
 \chi^2(Q,P_0^{\otimes n})\ge
 \frac{(Q(A)-p_0)^2}{p_0(1-p_0)}
 \ge\frac{(1-2\alpha)^2}{\alpha(1-\alpha)}\ge\frac1{2\alpha}.
\]
Absolute continuity rules out $p_0=0$. Taking logarithms and using
$\log(1+D_0)\le D_0$ and $\ell\ge m/3$ proves the bound.
\end{proof}

\key{Two different costs.} The factor $K$ pays for seeing the
relevant coordinate. Even once it is seen, estimating the small
change in the sign probability costs order $\eta^{-2}$. Testing
a mixture forces the dimension and confidence terms for the integer
alone. There is no requirement to locate the changed coordinate.

\key{Unequal ranks.} The upper bound holds with $p+q+1$ in place of
$2m+1$. For $m\ge2$ and $K\ge p+q+1$, the lower bound still holds.
Add $|p-q|$ disjoint slots of mass $1/(K-1)$ to either construction,
each with a fresh fair sign on one extra coordinate of the larger
view only. This adds no cross correlation. For unbounded aspect
ratios the two logarithms need not match.

\sephead{One signal at the smallest leverage bound}\label{scalar}
When $p=q=1$ and the signals are not perfectly correlated, the constant
and the two features span three dimensions. Leverage has mean three.
If its upper bound is also three, every row must have the same
whitened length. The shape of the support now gives information
that the sample correlation alone can miss.

\begin{theorem}[The scalar transition]\label{transition}
For $m=1$, $3\le K\le4$ and $\kappa=K-3$, with unknown marginals,
\[
 N\asymp\left[\frac1\eta+
      \min\!\left\{\frac1{\eta^2},\frac{\kappa}{\eta^3}\right\}\right]
                         \log\frac1\alpha .
\]
The constants are universal. The threshold and confidence conventions
are those of Theorem~\ref{gaprate}.
\end{theorem}

In particular, for a fixed interior threshold, the gap dependence at
$K=3$ is linear in $1/\Delta$. It becomes quadratic once the slack
$\kappa$ reaches order $\eta$. The following proof uses feasible
moments to establish an upper bound. It does not give a comparably
simple replacement for sample CCA in arbitrary dimensions.

\key{One block of observations.} Use $s$ rows with sample average
$P_s$. For scalar raw features put $\phi=(1,X_0,Y_0)^\top$,
$M=\E\phi\phi^\top$ and $\widehat M=P_s\phi\phi^\top$. If the raw sample span including the intercept
has dimension below three, return one. This is always correct for
singular $M$. For nonsingular $M$ the event has probability at most
$2(1-1/K)^{s-1}$ by Theorem~\ref{samplethm}. For vector features of
marginal rank one, after this rank check use any empirically nonconstant
coordinate per view. Such choices differ only by invertible affine changes
almost surely.

Otherwise consider positive definite matrices $A$ with $A_{00}=1$
and $\ell_A=\phi^\top A^{-1}\phi$. Require
\[
 \ell_A\le K\text{ on all rows},\qquad P_s(K-\ell_A)\le 100\kappa.
\]
Also require, for every symmetric $B$ and a universal constant $C$,
\begin{equation}\label{feas}
 \left|\tr((\widehat M-A)B)\right|
 \le C\left(\sqrt{\frac{P_s[(\phi^\top B\phi)^2]}{s}}
        +\frac{\|A^{1/2}BA^{1/2}\|_F}{s}\right).
\end{equation}
Return one if any such $A$ predicts $d_\tau=1$ using its centered
correlation. Otherwise return zero. The rule is measurable by real
quantifier elimination. In particular, the squared norm in
\eqref{feas} is $\tr(ABAB)$, and centering uses the first row of $A$.
All tests are invariant under the affine coordinate choices above.

\sephead{How the support controls the error}\label{scalarupper}
\begin{proof}[Proof of Theorem~\ref{transition}, upper bound]
Assume $M$ nonsingular. Change coordinates for analysis by whitening
the joint pair after centering, retaining the intercept. Thus $M=I$,
$\|\phi\|^2\le4$. Transform candidates and tests by congruence, keeping
the two original feature functionals for the final correlation.

\key{Feasibility of the truth.} The mean slack of $I$ is $\kappa$,
so Markov's inequality suffices for its sample constraint (zero
slack holds identically if $\kappa=0$). Represent $\phi\phi^\top$
as a vector $w$ in a Frobenius orthonormal basis of the six symmetric
coordinates. Write $Q=\E ww^\top$ and $H=(Q+cI/s)^{-1/2}$,
where $c=10^5$. Since $\E\|Hw\|^2\le6$ and $\|Hw\|^2\le16s/c$,
independence gives
\[
 \E\|H(P_s-\E)w\|^2\le 6/s,\qquad
 \E\|H[(P_s-\E)ww^\top]H\|_F^2
       \le \E\|Hw\|^4/s\le 96/c .
\]
Except with probability $0.02$, the first norm is at most
$\sqrt{600/s}$ and the second is at most $1/2$. The latter implies
$Q\preceq 2P_s ww^\top+cI/s$. Apply Cauchy--Schwarz to the first
bound with $H^{-1}$ on the vector of $B$ to obtain \eqref{feas}
for $I$, for instance with $C=10^4$.

\key{All feasible moments agree.} On this event with $I$ feasible,
apply both tests to $B=uu^\top$, $\|u\|=1$. Then
$|u^\top(A-I)u|\le C(8/\sqrt{s}+(1+u^\top Au)/s)$.
For sufficiently large universal $s$ this forces $t=\|A-I\|_F\le1/2$.
Now use $B=A^{-1}-I$. The difference $\phi^\top B\phi$ is at most
$8t$ in absolute value. Adding the two nonnegative slacks gives
$P_s|\phi^\top B\phi|\le 200\kappa$. Multiplying these bounds controls
the empirical second moment. Subtract the two moment comparisons to get
\[
 \tfrac23 t^2\le|\tr((A-I)B)|
 \ \lesssim\ \sqrt{t\kappa/s}+t/s.
\]
The first inequality sums $(\lambda-1)^2/\lambda$ over eigenvalues of
$A$. The two norm terms are at most $2t$ and $t$ before scaling.
If the square root dominates, divide by $\sqrt{t}$ for $t>0$.
Otherwise divide by $t$. Hence $t\lesssim(\kappa/s)^{1/3}+1/s$.

For $s\ge C'(\eta^{-1}+\kappa\eta^{-3})$ this gives $t\le\eta/4$.
The variance comparison of Theorem~\ref{prices} applies to any such
moment form by minimizing over constants. Page~\pageref{gapupper}
then certifies the count. Including rank failure, block error is
below $1/4$. A majority of $O(\log(1/\alpha))$ independent blocks
suffices by Hoeffding's inequality. Take the better of this bound
and the ordinary sample bound on page~\pageref{gapupper}.
\end{proof}

\sephead{Two ways to hide a weak change}\label{scalarlower}
\begin{proof}[Proof of Theorem~\ref{transition}, lower bound]
For $\eta>1/8$, Theorem~\ref{hard} suffices. Otherwise put
\[
 k_\pm=\frac{r_\pm}{2-r_\pm},\qquad c=\sqrt{k_-k_+},\qquad
 t=\frac{\sqrt{k_+}-\sqrt{k_-}}{\sqrt{k_+}+\sqrt{k_-}} .
\]
Then $k_\pm=c(1\pm t)/(1\mp t)$ and $\eta/2\le t\le\eta$.
Indeed $2\operatorname{arctanh}t=\operatorname{arctanh}\eta+
\operatorname{arctanh}(b\eta/(2-b))$, with $0<b\le1$.
Use a centered pair $(F,G)$ with independent fair signs on its
nonzero entries. Observe $X_0=F+\sqrt c\,G$, $Y_0=F-\sqrt c\,G$.
A variance ratio $\E G^2/\E F^2=(1\pm t)/(1\mp t)$ yields
correlation $(1-k_\pm)/(1+k_\pm)=1-r_\pm$. The counts differ.
Leverage minus one is $F^2/\E F^2+G^2/\E G^2$.

\key{A rare distinction.} With probability $1-w$, $w=t/(1+t)$,
use absolute coordinates $(1,1)$. Otherwise use $(a,0)$ under one
law and $(0,a)$ under the other, with $a^2=2(1-w)/(1-2w)$.
The variances are $1-w$ and $(1-w)/(1-2w)$ in either order,
and $1-2w=(1-t)/(1+t)$.
This gives the required ratios and leverage exactly three on every
atom. With probability $(1-w)^n$ only common atoms occur, so the
worst error is at least $(1-w)^n/2$. Thus $n\gtrsim t^{-1}\log(1/\alpha)$.

\key{A small change of frequency.} If $\kappa<64t^2$ the preceding
bound suffices. Otherwise set
\[
 u=\min\{1/4,\kappa/(32t)\},\quad h=1-2ut,\quad
 z=\frac{th}{u(1-2t)},\quad a^2=2(1-2t).
\]
Now $u\ge2t$, $z\le2/3$. Use $(1,1)$ in absolute value with mass
$1-u$ and the two axis points with masses $u(1\pm z)/2$, interchanged
between the laws. The variances are $h(1\pm t)$. On an axis the
leverage contribution is at most $2(1-2t)/(h(1-t))\le2$. At a common
point it is $2/[h(1-t^2)]\le2+\kappa$, since
$2ut+t^2\le5\kappa/64$ and $\kappa\le1$.

The one-row chi-square divergence is $4uz^2/(1-z^2)\lesssim t^2/u$.
As on page~\pageref{testgap}, the product divergence must be at least
$1/(2\alpha)$. Hence $n\gtrsim (u/t^2)\log(1/\alpha)$. Taking the larger
lower bound proves the claim. These scalar constructions may change
the marginal laws, so the conclusion here is for $N$ alone.
\end{proof}

\sephead{What the sample bounds measure}\label{relatedgap}
\key{Reading the rate.} Suppose two encoders have the same marginal
rank $m\ge2$. A tolerance of $10\%$ and a gap of two percentage
points allow errors up to $8\%$ or from $12\%$ onwards. The
procedure counts empirical errors up to $10\%$. Here are three
examples of the factor multiplying $K\log(m/\alpha)$ in
Theorem~\ref{gaprate}, up to constant factors.
\begin{center}
\begin{tabular}{@{}lrrr@{}}
\toprule
Tolerance $\tau$ & Gap $\Delta$ & Excluded errors
 & $\tau^2(1-\tau)/\Delta^2$\\
\midrule
$0.10$ & $0.020$ & $(0.08,0.12)$   & $22.50$\\
$0.10$ & $0.010$ & $(0.09,0.11)$   & $90.00$\\
$0.99$ & $0.005$ & $(0.985,0.995)$ & $392.04$\\
\bottomrule
\end{tabular}
\end{center}
Halving the gap in the first row quadruples this factor. These are
hypothetical populations. The observed count on page~\pageref{digits}
by itself supplies no population gap for new images. For a prescribed
confidence level one can instead report the interval of
Theorem~\ref{prices} and check whether its endpoints agree.

\key{When sample CCA loses a power.} Fix $0<\tau<1$ and take
$\Delta\downarrow0$. Let $(F,G)$ be uniform on the four signed unit
axis vectors. Use $X_0=F+\sqrt{k_-}G$ and $Y_0=F-\sqrt{k_-}G$ as
on page~\pageref{scalarlower}. Here $K=3$ and $a=\tau-\Delta$.
If $J$ is the sample proportion on the first axis, the uncentered
correlation is $f(J)=(J-k_-(1-J))/(J+k_-(1-J))$.
Centering changes it by $O_{\Pr}(n^{-1})$ because both means are
$O_{\Pr}(n^{-1/2})$. Now $f(1/2)=\sqrt{1-a}$, $f'(1/2)=2a$ and
$\sqrt n(2J-1)$ converges to a standard normal. Taylor expansion
therefore gives
\[
 \sqrt n(\widehat a-a)\ \Longrightarrow\
       \mathcal N(0,4\tau^2(1-\tau)).
\]
The denominators stay bounded away from zero near $J=1/2$.
If $n\to\infty$ and $n\Delta^2\to0$, the ordinary threshold rule
errs with probability tending to $1/2$. Theorem~\ref{transition}
achieves fixed high confidence already at order $1/\Delta$.

\key{What is being estimated?} Song et al.~\cite{song} estimate the
number of correlated components together with the dimension retained
by principal component analysis. Gao et al.~\cite{gao} study the
sample size for learning canonical directions, and Ma and Li~\cite{ma}
give minimax bounds for canonical subspaces. In our problem a tie of
any multiplicity is harmless away from the threshold. Only the
number on each side matters. A gap between consecutive nonzero
correlations can be absent even when the count is easy.

\key{Why a separate lower bound?} An estimator that recovers a
subspace also gives its dimension, but difficulty estimating the
subspace need not make its dimension difficult to recover.
Cai, Ma and Wu~\cite{cai} study rank detection for sparse spiked
covariances. Here the rank of the joint moment can stay fixed while
the answer changes. In the construction on page~\pageref{rotations}
even the two full marginal laws agree. The hard part is the change
in how the two views are paired.

\key{Scope of the guarantees.} We assume fixed encoders and exact
paired observations. The bounds concern the worst law under the
stated joint leverage cap and gap. They do not specify the best
leading constant, describe noisy observations of the underlying
features, or give a sample guarantee after choosing the encoders
on the same rows.

\sephead{Scope and reproducibility}
The sample problem is related to stable least squares~\cite{cdl},
randomized CCA~\cite{avron}, angle-preserving embeddings~\cite{jiao}
and statistical recovery of canonical subspaces~\cite{ma}. The
concentration and variational tools are classical. Our comparison
fixes both marginal laws in Theorems~\ref{hard} and~\ref{gaprate}, asks for a single integer
and relates the same embedding to the extra cost at every width.
The orbit result uses the standard decomposition by simple types.

\key{Limits.} Leverage must be bounded on the joint population.
Near-perfect correlations do not certify exact identities in noisy
measurements. The experiment has one training run per architecture
on one dataset. It leaves open the cause of the observed similarity
and how it changes on new image distributions.

{\raggedright\key{Reproduction.} In \texttt{anc/}, run \texttt{restore.py} with Python and NumPy to restore the supplied arrays. Then run \texttt{verify.py},
\texttt{verify\_threshold.py}, \texttt{experiment.py} and \texttt{check\_finite.py --mnist}.
The last check recomputes the three tables by Cholesky whitening and
residual covariances. The weights, seeds, cap certificate and numerical
tables are in \texttt{weights/} and \texttt{results.json}. To train again
run \texttt{train\_digits.py} and then \texttt{experiment.py --retrained}.\par}

\begingroup\small
\renewcommand{\refname}{Sources}

\endgroup
\end{document}